\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Algebraic and elementary primitives of every order}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  We characterize the algebraic functions that have elementary
primitives of every order. The representation on their branches
must have no irreducible constituent in the first cohomology
of the compact Galois cover. The same test guarantees elementary
primitives of every order after multiplication by any rational
function. A separate criterion characterizes primitives that
are themselves algebraic.

For an irreducible equation of degree $m$ in the variable and
$d$ in the function, one elementary primitive of order
$2d+(d+1)m+3\binom d2$ suffices. We calculate the rank of
polynomial moments on relative cycles and use a single
Wronskian for several independent obstructions. For products
of rational powers times a polynomial the resulting order
bound is sharp under explicit conditions on the exponents.

\end{abstract}

\section{How many primitives does an algebraic function have?}

Take $h(t)=1/t$. Even the first primitive needs a logarithm.
Allow logarithms and the answer changes completely. Every
rational function has an elementary primitive of every order.
Indeed, partial fractions integrate any polynomial multiple
once, and the binomial expansion of $(t-u)^{k-1}$ turns
these answers into a primitive of order $k$.

For algebraic functions, a single elementary integral can be
misleading. On $y^2=t(t-1)(t-2)$ put $h=dy/dt$. Its first
primitive is $y$. A second one would require integrating
$y\,dt$. How far could we continue if we chose a different
algebraic integrand on the same curve?

Let \(h\) be a nonzero algebraic function over \(\mathbb C(t)\). A primitive of order \(k\) is a function with \(k\)th derivative \(h\) with respect to \(t\). Elementary functions are formed by field operations, algebraic extensions, exponentials and logarithms, with constants \(\mathbb C\).

At an ordinary base point take the complex vector space \(W\) spanned by the germs of all branches of \(h\). Its monodromy group \(G\) acts by continuation. Set \(r=\dim W-\dim W^G\). For \(b\) on the sphere let \(c_b\) be the rank of \(1-T_b\) on \(W\), where \(T_b\) is continuation once around \(b\). For finite \(b\) let \(a_b\) be the codimension in \(W\) of the combinations holomorphic in \(t\) at \(b\). Transport all branches along the same path to a neighborhood of \(b\). A different path permutes the branches and preserves these dimensions.

\begin{statementblock}{Theorem}{main}{Two tests for primitives of every order}

The following criteria hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There are algebraic primitives of every order exactly when \(\sum_{b\ne\infty}a_b=r\).
\item
  There are elementary primitives of every order exactly when \(\sum_{b\in\mathbb P^1}c_b=2r\). In this case every rational multiple of \(h\) also has elementary primitives of every order.
\end{enumerate}

If the irreducible polynomial relation has degree \(m\) in \(t\) and \(d\) in \(h\), it suffices to have one primitive of the indicated kind and order

\[ \begin{aligned}
 K_{\rm alg}&=d+m+\binom d2,\\
 K_{\rm elem}&=2d+(d+1)m+3\binom d2.
 \end{aligned}\]

These are sufficient orders. They do not require knowledge of the branch points.

\prooflink{main}{Proof}\end{statementblock}

\subsection{A branch that changes sign}

For the cubic square root $y$ above, the two branches span
a line. Going around each of $0,1,2,\infty$ changes its sign.
Thus $r=1$ and the four ranks add to four, twice the allowed
value. In fact $y$ itself has no elementary primitive.
The sharp test in the last section gives this by taking a
constant polynomial and three exponents $1/2$. Hence the
derivative $h$ in the example stops after one integration.

The same calculation explains why elementary integration
can be easier to test at \emph{every} order than at a single
one. At a single order logarithms lead to a question about
principal divisors. At all orders, polynomial multiples
supply a whole space of differentials. A nonzero compact
obstruction already appears among the differentials with
zero residues, where logarithms cannot help. In the absence
of that obstruction, one rational projection supplies the
principal divisors for every rational multiplier.

\subsection{The stability question}

Chen~\cite[Problem~3.6 and Section~5]{chen} asks which elementary
functions are stable under repeated integration and proposes
a form for the algebraic functions with algebraic primitives
of every order. We answer the first question for algebraic
inputs. The cubic inverse below disproves the proposed form
in the cited preprint. Chen, Feng, Guo and Lu~\cite{finite}
study the differential order of iterated integrals of D-finite
functions. Sahu, Seiss and Srinivasan~\cite[Theorem~1.2]{sahu}
give a Liouville representation for iterated primitives.
Here the tests use only the original branches and their
local behavior.

We follow the passage from moments to sheet relations
of Gavrilov and Pakovich~\cite[Theorem~2.1]{gp}.
Keeping the endpoint constraints and the polar coefficients
gives the exact rank. Batenkov and Binyamini~\cite[Theorem~1]{bb}
use branch Wronskians for polynomial moments. We adjoin
the Cauchy transforms themselves to the branches and
charge all independent obstructions against one pole bound.
The compact character formula is classical
\cite[Theorem~5.10]{rojas}. We derive it here to show how
its vanishing removes both compact periods and the divisor
condition in Liouville's theorem~\cite[Theorems~6--8]{khov}.

\section{A cubic counterexample}\label{sec:1}

\href{https://arxiv.org/pdf/2202.06305\#page=14}{Chen, Section 5, first problem, arXiv v1} asks for all stable algebraic functions and conjectures they are finite sums of polynomial multiples of shifted rational powers, excluding negative integral powers.

Let \(t=z^3-z\). Every polynomial in \(z\) has a primitive of the same kind. Simply integrate its product with \(3z^2-1\) in \(z\). In particular \(z\) is stable. Its three branches have transitive monodromy with a transposition at either simple finite critical value, hence group \(S_3\). Every proposed sum belongs to a compositum of cyclic radical extensions over \(\mathbb C(t)\) and has abelian monodromy. This disproves the stated form independently of the classification below. The same construction works for every polynomial inverse with nonabelian monodromy.

\section{Exact rank of relative moments}\label{sec:2}

Let \(t:Y\to\mathbb P^1\) be a finite map from a smooth complete complex curve, possibly disconnected. Take a meromorphic \(h\) on \(Y\) and remove the poles of \(t\) and \(h\,dt\). Mark a finite set \(E\) of remaining points. For complex chains with boundary supported on \(E\) consider the sequences

\[                     \left(\int_\gamma t^j h\,dt\right)_{j\ge0}.\]

We compute the dimension of their span. Without marks this counts obstructions to algebraic integration of polynomial multiples of \(h\). When all periods vanish, the form has zero residues and integrates without logarithms to a single-valued meromorphic primitive.

Label the \(d\) sheets at an ordinary base point. Let \(H\) be the column of values of \(h\) and \(V\subset\mathbb C^d\) the span of its values in a disk, equivalently the annihilator of all constant relations on the germs. It is invariant under monodromy \(G\). Write \(s=\dim V\) and \(r=s-\dim V^G\). At each finite branch value, pole image or mark image \(b\) transport the labels along a path to its disk and let \(T_b\) be a positive meridian. Put

\[ c_b=\operatorname{rank}_V(1-T_b),\qquad
 q_b=\dim\langle [(t-b)^{-j}]H:j>0\rangle,\quad a_b=c_b+q_b .\]

Here the brackets extract coefficients at negative integer exponents in the Puiseux expansion. Thus \(a_b\) is the codimension in the scalar branch span of the germs holomorphic in \(t\) at \(b\). The moving part has no integral powers and the invariant part loses \(q_b\) dimensions to poles.

Let \(J_b\) be the image of \(V^{T_b}\) on the marks over \(b\), reading one entry per marked cycle. Write \(J=\bigoplus_b J_b\) inside \(\mathbb C^E\) and let \(K\) consist of arbitrary constants on the marks of each connected component of \(Y\).

\begin{statementblock}{Theorem}{rank}{Rank of relative moments}

The rank is exactly

\[                  \sum_b a_b-r+\dim J-\dim(J\cap K).\]

\end{statementblock}

\begin{namedproof}{Theorem}{rank}{Proof}

Use straight segments from a general base point to the distinct \(b\) with disjoint interiors. For a polynomial \(p\) record vectors of integrals of \(pH\,dt\) around the corresponding based meridians. Also record integrals along the segments ending on marked sheets, averaged over each marked cycle. The loop vectors belong to \((1-T_b)V\) plus the span of the negative integral coefficients. Projection onto invariants gives \(2\pi i\) times the residue of the averaged form. These residue coordinates are jointly onto their spans by polynomial interpolation of independent jets. The averaged mark vectors lie in \(J_b\). Loop vectors and averages determine the individual endpoint integrals since a lifted meridian followed by the path from its ending sheet gives the original integral by shrinking the little circle at the regular endpoint.

Even with residues fixed at zero the remaining coordinates fill \(\bigoplus_b((1-T_b)V\oplus J_b)\). Multiply all polynomials by a fixed polynomial vanishing to high order at every \(b\). Loops shrink to integrals on the segments with densities \((1-T_b)H\) up to sign. For marks use the projection of the averaged \(H\) to those entries. After multiplication the densities are continuous up to the ends. A relation for every polynomial gives a measure on this star with every moment zero. Its Cauchy transform vanishes near infinity by expansion and on the connected complement by continuation. Its jump across each open segment recovers the analytic density by the residue theorem. Thus every density vanishes. On each segment \(H\) spans \(V\) by continuation. The moving and averaged maps use complementary summands of \(V\), so the relation is zero.

The loop data are invisible on closed lifts precisely when they are differences of one vector of initial constants under the permutations. Indeed integration from one point per component constructs those constants, and the meridians generate all paths between sheets over the punctured base. Projection to \(V\) along an invariant complement preserves these differences, accounting for exactly \(r\) dimensions. The averaged mark integrals must then cancel the averaged initial constants up to a constant per component for all relative periods to vanish. Given initial constants in \(V\) this cancellation is possible in \(J\), with freedom \(J\cap K\). Subtracting the kernel dimension gives the formula.\end{namedproof}

For \(E\) empty the defects \(\sum c_b-r\) and \(\sum q_b\) are nonnegative by intersecting the fixed spaces of generating meridians. Integration by parts identifies vanishing of the first \(N\) classes with existence of an \(N\)-fold primitive. If \(h=\partial k\) then \([t^j h\,dt]=-j[t^{j-1}k\,dt]\), where \(\partial=d/dt\). One may remove all points above branch values for iteration. This changes no exactness test since a derivative cannot hide a pole of its primitive as a differential. Normalized trace descends any algebraic primitive to the function field. Thus vanishing of the two defects classifies stability.

\section{A stopping bound for individual paths}\label{sec:3}

Let \(P\) be the total pole degree of \(h\) on \(Y\), let \(e_b\) equal one if there is a mark over \(b\) and zero otherwise, and assume \(h\ne0\). Set \(B_j(u)=ju-\binom u2\) and

\[ N=\max\left\{0,\
 P+\sum_b B_s(a_b+e_b)-\binom{s+1}2,\
 P+\sum_b B_{s-1}(a_b)-\binom s2\right\}.\]

\begin{statementblock}{Theorem}{bound}{A finite test for each path}

For each complex relative cycle, vanishing of the first \(N\) moments, starting at zero, forces all moments to vanish. In particular these moments attain the full rank above.

\end{statementblock}

\begin{namedproof}{Theorem}{bound}{Proof}

Write \(I(z)=\int_\gamma h\,dt/(z-t)\). If the first nonzero moment has index \(k\), then \(I\) has order \(k+1\) at infinity. Let \(W\) be the \(s\)-dimensional space of scalar branch combinations. Across a regular path arc the Cauchy jump is a constant multiple of a branch, so continuation of \(I\) adds elements of \(W\). One may deform the chain before starting near infinity, keeping its endpoints, to project to polygonal arcs away from all other exceptional values, with radial end segments.

At each finite \(b\), modulo \(W\), a determination has the form \(A(z)+B(z)\log(z-b)\) with \(A,B\) holomorphic there, \(B\in W\) and \(B=0\) without a mark. Indeed keep the rest of the path off the disk. At an endpoint take a radial arc in \(t-b=u^e\), where \(u\) is a local coordinate. The numerator \(h\,dt\) is holomorphic in \(u\). Divide its analytic coefficient by \(u^e-(z-b)\) with remainder of degree below \(e\). The divisible part integrates holomorphically. Partial fractions of the remainder give logarithms with coefficients proportional to the values of \(h\) at the \(e\) roots. Each simple fraction integrates to a difference of logarithms at a fixed nonzero endpoint and at zero. The former sum is holomorphic by the root sum since the poles in the root coordinate have order at most \(e-1\). The latter gives a constant combination of branches and a logarithm times their average, regular by the same pole bound. This includes critical endpoints.

If \(I\notin W\), take the Wronskian of a basis of \(W\) and \(I\). Otherwise take a basis of \(W\) containing \(I\). Write \(j+1\) for the number of columns. The determinant is nonzero. Some positive power is rational since the monodromy determinant has finite order and the entries have moderate growth. At infinity its order before powering is at least

\[                    k+1-P_\infty+\binom{j+1}2 ,\]

where \(P_b\) counts poles above \(b\). Indeed keep \(I\) as one column and choose the others among distinct branches. Differentiation raises order at infinity by at least one.

At finite \(b\) in the augmented case subtract a branch combination from \(I\) as above. In \(W\) take a basis with \(s-a_b\) holomorphic columns. Only \(u=a_b+e_b\) columns can lose order by differentiation in the augmented case, or \(u=a_b\) in the dependent case. They use distinct rows, costing at most \(B_j(u)\) orders. Their undifferentiated pole cost totals at most \(P_b\) in each nonzero term. Indeed expand just the \(a_b\) potentially singular algebraic columns in original branches by multilinearity, keeping all holomorphic columns intact. No branch occurs twice, and an upstairs pole of order \(p\) contributes at most \(p/e\) on each of \(e\) sheets. A logarithm costs no power before differentiation. Hence the finite order is at least \(-P_b-B_j(u)\). Summing orders gives \(k+1\le N\).\end{namedproof}

\subsection{Several obstructions at once}\label{several-obstructions-at-once}

With no marks, let \(k_1<\cdots<k_u\) be the first nonzero indices of a basis in echelon form for \textbf{any} \(u\)-dimensional space of period sequences. For each \(b\) let \(P_b^*\) be the sum of the largest \(\min(s,d)\) local pole orders of the \(d\) branches, assigning zero to a regular branch. Count orders in the base parameter, including fractions. Put \(P^*=\sum_b P_b^*\le P\), including infinity. Then

\[ \sum_{i=1}^u(k_i+1)\le
 C_u:=P^*+\max_{s\le n\le s+u}
 \left(\sum_{b\ne\infty}B_{n-1}(a_b)-\binom n2\right).\]

Indeed adjoin all \(u\) Cauchy transforms to \(W\) and take a basis of their sum, of dimension \(n\). Continuation acts trivially modulo \(W\), so the determinant argument still applies. At infinity keep all \(u\) transforms and complete with branches. At each finite point start instead with \(W\) and complete with transforms. These can all be made holomorphic by subtracting elements of \(W\) since there are no endpoints. The same row count applies, and every pole estimate uses at most \(s\) distinct branches. Summing proves the inequality, including when some transforms already lie in \(W\).

Suppose the moments are taken modulo a linear space of forms containing the exact forms, and have rank at least \(u\) there. Then among the first

\[              \left\lfloor(C_u-\binom u2)/u\right\rfloor\]

moments there is a nonzero class. In fact the periods separate the finite-dimensional moment span modulo exact forms. Hence any \(u\) independent functionals on its indicated quotient are represented there by complex cycles. If the first \(L\) classes vanish then \(k_i\ge L+i-1\). This proves the claim. For algebraic primitives take \(u=\sum_b a_b-r>0\) with the sum over finite points.

\subsection{Polynomial moments on an interval}\label{polynomial-moments-on-an-interval}

For \(t=p(x)\) of degree \(d\ge1\) and \(\omega=q(x)\,dx\) with \(\deg q=m\), take \(Y=\mathbb P^1\), \(h=q/p'\), and mark the two endpoints. At a finite point of ramification index \(e\) the form is regular, so the nontrivial Fourier modes of \(h\) have orders at least the corresponding representatives \(-1/e,\ldots,-(e-1)/e\) and the average is holomorphic. Consequently \(\sum a_b\le d-1\). For any two complex endpoints, if the first nonzero integral \(\int_a^b p(x)^k q(x)\,dx\) has index \(k\), then

\[                         k+1\le m+1+\binom d2 .\]

Indeed select the finite moving columns from these Fourier modes. Their total pole cost is at most \((d-1)/2\) by summing over all finite cycles. At infinity choose the \(j\) columns besides \(I\) from the modes of the unique \(d\)-cycle, extending \(I\) to a basis in the dependent case. Their orders are distinct modulo integers and at least \((d-1-m)/d\). The same determinant therefore gives

\[ k+1\le j(d+1)-\binom{j+1}2+\frac{d-1}2
                  -\frac{j(d-1-m)+\binom j2}{d}.\]

Subtracting \(m+1+\binom d2\) on the right leaves \(w(3-w)/2-w(2m+w+3)/(2d)<1\) for \(w=d-j\ge0\). Use integrality. Equality in the claimed bound occurs for \(p=x^2+ax\), \(a^2=12/35\), \(q=x^2-1/3-4x/(15a)\) on \([-1,1]\). Direct expansion gives the first four moments \(0,0,0,1024/55125\).

This improves the quadratic coefficient in \href{https://arxiv.org/pdf/1504.02208\#page=2}{the first theorem of Batenkov and Binyamini}. Their Section 4 already uses a Wronskian of branches. Adjoining the transform itself avoids estimating coefficients of the scalar differential equation separately. The local continuation mechanism is classical, compare \href{https://arxiv.org/pdf/math/0312353\#page=15}{Pakovich, Roytvarf and Yomdin, Section 3}. This comparison does not establish an optimal bound.

For \(t=x^2\) and \(h=x\), marking \(x=\pm1\) gives \(J\) the difference line and \(J\cap K=0\). The rank is one although every closed moment vanishes. For \(t=x\), \(h=x^{-m}\), \(m>0\), a circle around zero gives its first nonzero moment exactly at \(m-1\). The dependent case in the proof allows a nonzero transform lying in \(W\) (for example \(h=1/x\)).

\section{Elementary primitives and rational multipliers}\label{sec:4}

Let \(h\ne0\) be algebraic over \(\mathbb C(t)\), take \(Y\) to be the complete curve of \(\mathbb C(t,h)\) and take no marks. Elementary primitives may use algebraic extensions, exponentials and logarithms, with constants \(\mathbb C\). Include the meridian at infinity in the sum below. Define

\[                  \Delta=\sum_{b\in\mathbb P^1} c_b-2r.\]

\begin{statementblock}{Theorem}{elementary}{Stability under rational multiplication}

The following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(h\) has elementary primitives of every order.
\item
  Every polynomial multiple of \(h\) in \(t\) has an elementary primitive.
\item
  \(\Delta=0\).
\item
  Every \textbf{rational} multiple of \(h\) in \(t\) has elementary primitives of every order.
\end{enumerate}

If \(\Delta>0\), the first \(N\) polynomial moments from the path bound span at least \(\Delta\) dimensions modulo elementarily integrable forms. Thus a single elementary primitive of order \(N\) suffices when \(N>0\). If \(N=0\) all polynomial moments are exact. The criterion uses only the branch representation and its inertia, with no test for torsion of individual divisor classes.

\end{statementblock}

\begin{namedproof}{Theorem}{elementary}{Proof}

Integration by parts gives 1 implies 2, also through degree \(N-1\) from an order \(N\) primitive. Conversely integrate \(p(t)h\) once for \(p=1,t,\ldots,t^{j-1}\) and take the binomial combination corresponding to the kernel \((t-u)^{j-1}/(j-1)!\) in the integration variable \(u\). Differentiation gives a \(j\)-fold primitive. This also applies to a fixed rational multiple.

For necessity the moment rank modulo exact forms is \(\sum_{b\ne\infty}(c_b+q_b)-r\). Finite residues cost at most \(\sum q_b\) dimensions since on each cycle the residue is the integral coefficient at exponent \(-1\) times the cycle length. The residues at infinity similarly lie in a rescaling of \(V^{T_\infty}\). When finite residues vanish, their sum is zero. Undoing the cycle lengths makes this the zero-sum condition on sheets. Its intersection with \(V^{T_\infty}\) has dimension \(r-c_\infty\) by averaging over the transitive group. Thus classes with all residues zero have dimension at least \(\Delta\).

In fact this dimension is exactly \(\Delta\). With finite residues zero, the rank proof allows arbitrary loop vectors in \((1-T_i)V\) on finite generating meridians. The product loop has integral ranging over the sum of \(T_1\cdots T_{i-1}(1-T_i)V\). By telescoping this is the sum of \((1-T_i)V\), the orthogonal complement of \(V^G\) in \(V\). Its projection onto infinity invariants has dimension \(r-c_\infty\) and records infinity residues up to the cycle lengths and a fixed nonzero factor.

A residue-free form with elementary primitive is exact by Liouville\textquotesingle s theorem. Indeed trace from an algebraic extension turns logarithmic differentials into logarithmic differentials of norms. A combination of them with zero residues is zero, by expanding the coefficients in a rational basis and clearing denominators to get functions with trivial divisors. See \href{https://www.math.toronto.edu/askold/2015\%20Faa1-e.pdf\#page=4}{Khovanskii, Theorems 6-8}. The finite cutoff spans the same classes, proving the quantitative claim.

For sufficiency let \(Z\) be the complete Galois closure with group \(G\). For a nontrivial simple representation \(U\), its multiplicity in \(H^1(Z,\mathbb C)\) equals

\[              \sum_b\operatorname{codim} U^{T_b}-2\dim U.\]

Indeed triangulate the sphere with branch points as vertices. Each open edge and face lifts to a regular permutation module, as does an ordinary vertex. At a branch vertex replace the regular module by the permutation module on inertia cosets. Take alternating sums, using triviality in degrees zero and two. This proves the formula, including multiplicities, by restriction to inertia. Consequently \(\Delta\ge0\). Equality means every nontrivial constituent of the branch span is absent from compact cohomology. The scalar branch span is dual to \(V\), and taking duals does not affect the formula. The trivial constituent is absent as well since the quotient is the sphere.

Let \(e\) be the sum of the central idempotents of \textbf{all} absent simple types. It belongs to \(\mathbb Q[G]\) since the cohomology representation is rational, so this collection is Galois invariant. It fixes the differential \(\eta=R(t)h\,dt\) on \(Z\) for any rational \(R\) and kills compact cohomology. Clear denominators by \(m>0\). The correspondence \(me\) acts as zero on the Jacobian of \(Z\): in \(\operatorname{Pic}^0 Z=H^1(Z,\mathcal O_Z)/H^1(Z,\mathbb Z)\) the numerator is an equivariant quotient of complex cohomology by Hodge decomposition. In particular \(me\) sends any degree-zero integral divisor to a principal divisor. Here the group action on forms and divisors is by inverse pullback throughout.

Write the residue divisor of \(\eta\) as a complex combination of integral differences of points, possible by the residue theorem. It is fixed by \(e\). Applying \(me\) to these differences and dividing by \(m\) therefore realizes it by a sum of logarithmic differentials. Apply \(e\) once more to that sum to keep it in the same image. The difference from \(\eta\) now has no residues and its compact cohomology class is killed by \(e\) while fixed by \(e\). Hence it is exact, by integration on the punctured compact curve. This gives an elementary primitive for every rational multiplier, and iteration gives 4. The implication to 1 is immediate.\end{namedproof}

\section{How many integrations suffice?}\label{sec:5}

\begin{namedproof}{Theorem}{main}{Proof}

Theorem \ref{thm:rank} without marks gives the algebraic criterion, and Theorem \ref{thm:elementary} gives the elementary one. Here the vector space \(V\) of values and the space \(W\) of scalar branches are dual via evaluation of a linear combination. Thus the ranks and codimensions in the two descriptions agree.

Suppose a criterion fails. Let \(u\) be the rank \(\sum_{b\ne\infty}a_b-r\) in the algebraic case, and take \(u=\Delta\) in the elementary case. Each is positive in its respective case. By the simultaneous estimate after Theorem \ref{thm:bound}, one of the first \(\lfloor(C_u-\binom u2)/u\rfloor\) moments has no primitive of the indicated kind.

On the smooth model of the irreducible equation the maps \(t,h\) have degrees \(d,m\) by counting generic fibers, with pole degree zero for constant \(h\). Hence \(s\le d\) and \(P^*\le P=m\). Also \(\sum q_b\le m\) over finite \(b\). Indeed each independent negative integral coefficient needs a distinct negative exponent, and at a given value their number cannot exceed the largest pole order upstairs.

Write \(S=\sum_{b\ne\infty}a_b\). For \(s\le n\le s+u\) the expression inside the maximum for \(C_u\) is at most \((n-1)S-\binom n2\). In the algebraic case \(S=u+r\le u+s\). Replacing \(S\) by \(u+s\) makes the bound nondecreasing up to \(n=s+u\), giving

\[ \frac{C_u-\binom u2}{u}
 \le s+\frac{m+\binom s2}{u}\le K_{\rm alg}.\]

In the elementary case \(S\le u+2s+m\). This adds at most \((s+u-1)(s+m)/u\) to the preceding upper bound. Thus

\[ \frac{C_u-\binom u2}{u}
 \le 2s+m+\frac{sm+3\binom s2}{u}
 \le K_{\rm elem}.\]

An order \(K\) primitive would integrate all the first \(K\) moments by parts. This proves Theorem \ref{thm:main}.\end{namedproof}

\subsection{A sharp test on products of powers}\label{a-sharp-test-on-products-of-powers}

For elementary primitives the simultaneous bound applies with \(u=\Delta\) when positive. Thus the pole contribution to the required order is divided by \(\Delta\). This saving is sharp even on a fixed curve.

Take \(q\ge2\) distinct complex numbers \(b_i\), put \(Q=\prod_i(t-b_i)\) and \(w=\prod_i(t-b_i)^{\lambda_i}\) with rational \(0<\lambda_i<1\) and nonintegral sum \(\sigma\). For \(h=pw\), \(p\) a nonzero polynomial of degree \(d_0\), we have \(s=1\), \(a_{b_i}=1\), \(\Delta=q-1\) and \(P^*=d_0+\sigma\). The maximum in \(C_{q-1}\) is \(\binom q2\). At each \(b_i\) the sole branch column has order at least \(\lambda_i\), so a derivative of order \(j\) costs at most \(j-\lambda_i\) there. Keeping that column in the finite-point basis saves \(\sum_i\lambda_i=\sigma\), canceling the fractional powers in the pole budget at infinity. Thus the first failure has index at most \(\lfloor d_0/(q-1)\rfloor\).

In fact for every \(L\ge0\) the entire space admitting an elementary primitive of order \(L\) in \(w\mathbb C[t]\) is

\[                    \partial^L(w Q^L\mathbb C[t]).\]

Every polynomial multiple of \(w\,dt\) has zero residues, including at infinity by nonintegrality. Hence elementary integrability of the first \(L\) moments gives exactness and an algebraic primitive of order \(L\). By trace and projection onto the character of \(w\) in the cyclic extension, take that primitive to be \(wR(t)\) with \(R\) rational. It cannot have poles at ordinary finite points. At \(b_i\) the first exponent \(\lambda_i+\operatorname{ord}_{b_i}R\) is nonintegral, so differentiation lowers it by exactly \(L\). This forces \(Q^L\mid R\). Conversely differentiation of \(wQ^L R_0\) for a polynomial \(R_0\) gives \(w\) times a polynomial of degree \(L(q-1)+\deg R_0\) when \(R_0\ne0\), by the same local calculation and the leading term at infinity. This proves the formula. For every \(d_0\) equality in the index bound follows by taking \(L=\lfloor d_0/(q-1)\rfloor\) and \(\deg R_0=d_0-L(q-1)\). In particular the original single-path estimate with its full pole cost need not measure the number of integrations possible.

The representation, rather than the genus of \(Y\) alone, matters. For \(h=\sqrt t+\sqrt{(t-1)(t-2)}\) the two characters each move at two points of the sphere, so \(\Delta=0\). The sum has four distinct conjugates and generates the biquadratic field, of genus one by its four simple inertia groups of order two. Yet \(h^2\) contains the third character, moving at all four values, and has \(\Delta=2\). Thus stability with elementary primitives is closed under arbitrary rational multiplication but can fail on squaring.

\section*{Contributions and review}
The author directed the research. OpenAI coding agents developed
the arguments, compared prior work and drafted the paper.
A separate agent reconstructed the moment rank, the Wronskian
estimates and the two stability criteria and checked the
bounds in terms of the input degrees. The arguments have
not received external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}